\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{A 410-site packing for independent sets in penny graphs}{\ResearchAdrian}{Independent sets in penny graphs}{Combinatorics}{Preprint}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\al}{\alpha}
\newcommand{\ports}[3]{[#1]\,[#2]^{#3}}
\renewcommand{\ResearchTitle}{A 410-site packing for \mbox{independent sets in penny graphs}}
\begin{document}
\ResearchOpening
\begin{center}\vspace{-9pt}\small\href{https://orcid.org/0009-0002-2789-4772}{ORCID 0009-0002-2789-4772}\end{center}
\begin{abstract}
Let $g(n)$ be the minimum independence number of a penny graph on $n$
vertices. We construct a periodic packing with 410 sites per cell.
A square of $M^2$ cells, trimmed at the boundary, has $410M^2-4M$ sites
and independence number exactly $128M^2$. Consequently
$\lim_{n\to\infty}g(n)/n\le 64/205$, improving Tom de Groot's upper
bound $69/221$ by $1/45305$. We use his rule for assigning shared sites
to blocks. A different arrangement of twelve blocks gives the gain.
We give the coordinates, finite checks and a matching selection for
these arrays. The value of the limit remains open.
\end{abstract}

\section{How many coins can we keep?}

Three equal coins touching in pairs allow us to keep just one if no two
kept coins may touch. Repeating this triangle far apart gives a fraction
of $1/3$. Can joining small groups of coins force a smaller fraction?

Take coins of diameter one with disjoint interiors. Their centres form
a finite set $P$ in the Euclidean plane with all distinct pairs at distance
at least one. Its \emph{penny graph} joins centres at distance one. Write
$\al(P)$ for the largest size of a subset with all distances strictly greater
than one, and $g(n)=\min_{|P|=n}\al(P)$ over these packings. Erd\H{o}s
asked for $g(n)$ or even its limiting ratio~\cite{erdos,problem}.

Pach and T\'oth~\cite{pt} gave the asymptotic upper bound $5/16$.
Tom de Groot~\cite[Theorem~1 and Proposition~10]{dg} proved
\[
  \frac{5-\sqrt5}{10}\ \le\ \lim_{n\to\infty}\frac{g(n)}{n}\
  \le\ \frac{69}{221}
\]
and attained $138M^2$ as the exact maximum on $442M^2-3M$ sites.
We keep the shared-site argument and change the packing.

\begin{theorem}\label{main}
For every integer $M\ge1$ there is a packing $P_M$ with
\[
 |P_M|=410M^2-4M,\qquad \al(P_M)=128M^2.
\]
In particular $\displaystyle\lim_{n\to\infty}g(n)/n\le
\frac{64}{205}=\frac{69}{221}-\frac{1}{45305}$.
\end{theorem}

The gain comes from using twelve blocks in place of thirteen.
The new cell has 32 fewer sites and the sum of its local bounds drops
by ten. This leaves just $221\cdot10-69\cdot32=2$ in the cross product.
The challenge is to realise all joins at once without overlaps while
keeping that two-unit margin.
\newpage
\section{Counting a shared site once}

We use the assignment argument of de Groot~\cite[Lemmas 7--9]{dg}.
A block has \emph{interior} sites belonging to it alone and \emph{ports}.
Each port specifies a shared site $h$ and one interior site $\ell$ of
the block. Two ports are joined by identifying their $h$'s. Their two
interior sites $\ell,\ell'$ must be at distance one. In either block
$|h-\ell|^2=3$. The \emph{augmented graph} of a block consists of its
unit contacts together with one artificial edge $h\ell$ per port.

\begin{lemma}\label{assign}
Take finitely many blocks of such a packing. Keep their interiors
and exactly those shared sites with both blocks present. The independence
number is at most the sum of the augmented independence numbers.
\end{lemma}
\begin{proof}
Given any independent set, assign each selected interior to its block.
At a selected $h$, at least one of $\ell,\ell'$ is absent since they touch.
Assign $h$ to a block whose corresponding interior is absent, choosing
either in a tie. Every selected site is counted once. Within any block
the assigned sites avoid all actual contacts by independence and all
artificial edges by construction. A missing boundary site only reduces
the available vertices. Summing proves the claim.
\end{proof}

\begin{figure}[h]
\centering
\input{cell.tex}
\caption{One set of 410 representatives drawn from the coordinates below.
The main drawing shows the 952 unit segments within the set. Large solid
dots give the selection and rings denote shared sites. The enlarged join
at lower left shows the real unit contact and the two artificial edges
(dashed), with other sites omitted.}\label{cell}
\end{figure}
\newpage
\section{Six blocks}

Identify the plane with $\mathbb C$. Put $I=i\sqrt3$, $W=(1+I)/2$,
$R=\sqrt{33}$ and $S=\sqrt{321}$. Write $[p,q]=p+qW$. In each row
of Table~\ref{rows} start at height $q_0$ and increase $q$ by one
per interval. An interval $(a,b)$ lists $[a,q],\ldots,[b,q]$, inclusively.
Number the interiors from zero within each block, in that order,
followed by any extra sites described below.

\begin{table}[h]
\centering
\caption{Triangular lattice rows of the interiors.}\label{rows}
\smallskip
\begin{tabular}{@{}lrl@{}}
\toprule
Block & $q_0$ & Intervals in increasing height\\
\midrule
$X$ & $-7$ & $(3,5),(2,5),(1,5),(0,5),(0,4),(0,3),(0,2)$\\
$Y$ & $-6$ & $(3,6),(0,5),(-1,4),(-1,4),(-1,3),(0,2)$\\
$G$ & $-2$ & $(-1,2),(-2,2),(-3,2),(-2,2),(-2,1),(-2,0)$\\
$C$ & $-2$ & $(-1,1),(-2,3),(-3,2),(-2,2),(-2,1),(-2,0)$\\
$B$ & $-4$ & $(0,2),(-1,2),(-1,2),(-1,2),(-1,1),(-2,-1),(-2,-2)$\\
$L$ & $-6$ & $(2,4),(1,4),(1,4),(1,4),(1,3),(0,2)$\\
\bottomrule
\end{tabular}
\end{table}

For $|b-a|^2=13$ use de Groot's diamond chain~\cite{dg}. Write
$z=(b-a)(57-IS)/78$. The ordered list $D(a,b)$ starts with
\[
  (t_0,t_1,t_2,t_3)=\bigl(a,\ a+(3-I)z/6,\ a+z,\ b\bigr).
\]
For $j=0,1,2$ append, plus sign first, the two points
\[
 (t_j+t_{j+1})/2\ \pm\ I(t_{j+1}-t_j)/6.
\]
Append $D([-3,3],[-4,0])$ to each of $G,C$ and $D([-3,2],[-2,-2])$
to $B$. For $L$ append $[0,-4]+\overline{W}\,\overline{w}$ for each
$w$ of $D(0,[-1,-3])$ in order. Conjugate both $W$ and $w$. The first
and fourth tips then lie at $[0,-4]$ and $[-1,0]$, respectively.
Append nothing to $X,Y$.

\begin{table}[h]
\centering
\caption{Ports in local coordinates. Each entry gives $h$ then $\ell$.
The superscript on the pair gives the sign $s\in\{1,-1\}$.}\label{ports}
\smallskip
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lcccc@{}}
\toprule
& 0 & 1 & 2 & 3\\
\midrule
$X$ & $\ports{0,0}{2,-1}{-}$ & $\ports{-1,-3}{0,-2}{-}$ & $\ports{5,-8}{3,-7}{-}$ & $\ports{6,-6}{5,-4}{+}$\\
$Y$ & $\ports{0,0}{2,-1}{-}$ & $\ports{-2,-3}{-1,-2}{-}$ & $\ports{2,-6}{0,-5}{-}$ & $\ports{5,-4}{6,-6}{-}$\\
$G$ & $\ports{-3,-1}{-1,-2}{+}$ & $\ports{3,-2}{2,0}{+}$ & $\ports{2,2}{0,3}{+}$ & \\
$C$ & $\ports{-3,-1}{-1,-2}{+}$ & $\ports{2,-2}{3,-1}{+}$ & $\ports{2,2}{0,3}{+}$ & \\
$B$ & $\ports{0,1}{-2,2}{+}$ & $\ports{1,-5}{2,-4}{+}$ & &\\
$L$ & $\ports{0,0}{2,-1}{-}$ & $\ports{3,-7}{4,-6}{+}$ & &\\
\bottomrule
\end{tabular}
\end{table}

We use de Groot's $G,C,B$~\cite[Tables 1--2]{dg}, reversing port
order for $G,C$. The interior contact counts of $X,Y,A$ are $71,69,70$,
where $A$ is his four-port block. The two shared sites have squared distance
$37$ in $L$, $31$ in his $B$ and $28$ in his $D$. Our contribution
is the assembly. Ignoring port roles, $Y$ and $A$ even have isomorphic
augmented graphs. Map $[p,q]$ to $[-2-p-q,p-1]$, reducing the first
output by one for inputs $[6,-6]$ and $[-2,-3]$. This bijection
preserves all 83 edges and takes interior 3 to the shared site of $A_3$.
\newpage
\section{Joining the blocks}\label{placement}

Write $J_1$ for the identity and $J_{-1}$ for complex conjugation.
To fit a moving port $(H,K,r)$ to a fixed port $(h,\ell,s)$, use
de Groot's isometry~\cite[Eq.~(2)]{dg} in the form
\[
 f(w)=h+aJ_e(w-H),\qquad e=-sr,\qquad
 a=\frac{(\ell-h)(15-sIR)J_{-e}(K-H)}{54}.
\]
Multiply all moving signs by $e$. Both arms have squared length three.
Thus $|a|=1$ and $f(K)-h=(\ell-h)(15-sIR)/18$. The last factor has
modulus one and real part $5/6$, giving $|\ell-f(K)|^2=1$.

Start with $X$ fixed. In order, fit $Y_3$ to $X_1$, $G_0$ to $Y_0$ and
$C_1$ to $G_1$, using subscripts for ports. Now $C_0$ joins $X_2$.
Translate all four blocks so the midpoint of the $h$'s at $Y_2$ and $X_0$
is zero. Add their half-turns about zero, denoted by primes. Fit $B_1$ to
$X_3$ and $L_1$ to $B_0$. Add their half-turns $B',L'$. Repeat the
cell at integer combinations of
\[
 U=\frac{621+33R+I(-15+R)}{36},\qquad
 V=\frac{-81+7R+I(-131-7R)}{12}.
\]
A cell is the list at one origin. It need not fit in a period parallelogram.

\begin{table}[h]
\centering
\caption{All joins. The first port is in the origin cell. Add the indicated
translation to the second port's entire block. The label is attached to
the first port's $h$ and is independent of which block later counts it.}
\label{joins}
\smallskip
\begin{tabular}{@{}rccc@{\qquad\qquad}rccc@{}}
\toprule
Label & First & Second & Shift & Label & First & Second & Shift\\
\midrule
392 & $X_0$ & $Y'_2$ & 0 & 401 & $C_2$ & $G'_2$ & $V$\\
393 & $X_1$ & $Y_3$ & 0 & 402 & $X'_1$ & $Y'_3$ & 0\\
394 & $X_2$ & $C_0$ & 0 & 403 & $X'_2$ & $C'_0$ & 0\\
395 & $X_3$ & $B_1$ & 0 & 404 & $X'_3$ & $B'_1$ & 0\\
396 & $Y_0$ & $G_0$ & 0 & 405 & $Y'_0$ & $G'_0$ & 0\\
397 & $Y_1$ & $L_0$ & $-U$ & 406 & $Y'_1$ & $L'_0$ & $U$\\
398 & $Y_2$ & $X'_0$ & 0 & 407 & $G'_1$ & $C'_1$ & 0\\
399 & $G_1$ & $C_1$ & 0 & 408 & $B_0$ & $L_1$ & 0\\
400 & $G_2$ & $C'_2$ & $V$ & 409 & $B'_0$ & $L'_1$ & 0\\
\bottomrule
\end{tabular}
\end{table}

Number all interiors consecutively, starting at zero, in block order
\[
  X,Y,G,C,X',Y',G',C',B,L,B',L'.
\]
These 392 interiors and the 18 first-port sites of Table~\ref{joins}
are the representatives $p_0,\ldots,p_{409}$ in Figure~\ref{cell}.
For example, the shared site at $L_0$ in the origin cell is $p_{397}+U$.
The offset for locating a site from the second block is the negative of
the shift printed in that table.

The two rings $X,Y,G,C$ and $X',Y',G',C'$ share sites 392 and 398.
Along $U$ the paths use $B,L$ and their turns. Along $V$ the two joins
400 and 401 need no extra connector.

\paragraph{Why trim the boundary?}
We follow de Groot's periodic checks and trimming
rule~\cite[Lemma~9 and Proposition~10]{dg}. Figure~\ref{cell} alone
allows \emph{at least 130} independent sites. Add 400 and 401 to the
128 marks. Site 400 has only two neighbours there, 79 and 83,
and 401 has only 116 and 120. All four are unmarked. Across $V$, sites
400 and 401 touch marks 254 and 217, respectively. Deleting
$397,400,401,406$ leaves the 406-site patch.
\newpage
\section{Finite verification}\label{checks}

We give the finite calculations in detail so they can be repeated from
the printed data. Use $x+Iy$ with $x,y$ in the rational span of
$1,R,S,RS$. Multiply by expanding with $R^2=33$, $S^2=321$,
$I^2=-3$. The four real basis elements are independent since $33,321$
and $33\cdot321$ are nonsquares. Indeed, if $S=u+vR$ for rational
$u,v$, squaring gives $uv=0$, contradicting the square classes. Compare
coefficients for equality. For a nonzero real value, bound each radical
$\sqrt d$ between $\lfloor\sqrt{d\,2^{2k}}\rfloor/2^k$ and this number
plus $2^{-k}$, increasing $k$ until the interval excludes zero.
All coordinates of the representatives and periods have denominators
dividing 2808 in this basis.

Here is an integer implementation of the comparison. With
$D_0=2808$, store each point as two four-tuples for $D_0x,D_0y$.
For $A=(a,b,c,d)$ the tuple for the square of its value is
\[
 Q(A)=\bigl(a^2+33b^2+321c^2+10593d^2,\ 2ab+642cd,\
  2ac+66bd,\ 2ad+2bc\bigr).
\]
Thus for the two difference tuples $A,B$ the sign test against unit
distance uses $Q(A)+3Q(B)-(D_0^2,0,0,0)$.

\paragraph{Joins.}
For each row of Table~\ref{joins} read $(h,\ell)$ and $(H,K)$ after
placement and let $T$ be the listed shift. Substitution gives
$h-H-T=0$ and $|\ell-K-T|^2=1$ in all 18 rows. Each port occurs
once. For example, relative to $p_{392}$ the first arm is
$(3-I)/2$ and the second is $(3-I)(15+IR)/36$.
These tests include the closing edge of each ring and the joins between
cells.

\paragraph{All translates.}
In coordinates $(x,y)$, where the actual height is $\sqrt3\,y$,
the list gives $|x_i|\le17$, $|y_i|\le8$. Also
$|U_x|\ge22$, $|U_y|\le1$, $|V_x|\le4$, $|V_y|\ge14$,
so the periods are independent. Compare $p_i$ with $p_j+mU+nV$.
If $|m|\ge|n|$ and $|m|\ge2$, the absolute horizontal gap is at least
$2(22-4)-34=2$. If $|n|>|m|$ and $|n|\ge2$, the gap in $y$ is at
least $2(14-1)-16=10$. Thus only $|m|,|n|\le1$ need checking.

For each shift below use all $0\le i,j<410$, requiring $i<j$ only
at zero shift. Negating the shift and exchanging indices covers the
rest. Write $p_i-p_j-mU-nV=x+Iy$. Count by the sign of
$x^2+3y^2-1$, testing the marks of Table~\ref{marks} at every equality.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(m,n)$ & $(0,0)$ & $(0,1)$ & $(1,-1)$ & $(1,0)$ & $(1,1)$\\
\midrule
Pairs tested & 83\,845 & 168\,100 & 168\,100 & 168\,100 & 168\,100\\
Negative & 0 & 0 & 0 & 0 & 0\\
Zero & 952 & 6 & 0 & 8 & 0\\
Zero with both marked & 0 & 0 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
These tests compare $756\,245$ pairs in total. The only identifications
are the prescribed joins, since distinct indexed sites never coincide.
Thus the translates form a packing. Repeating the same 128 marks in
every cell gives an independent set in the entire packing.
\newpage
\paragraph{Local independence numbers.}
For each of the six local lists append its ports' $h$'s in index
order, placing an edge for every pair at squared distance one and
then for each pair $h,\ell$ of Table~\ref{ports}. In this augmented
graph let $N[v]$ include $v$ and its neighbours. For a nonempty
vertex subset $A$, choose $v\in A$ minimising $|A\cap N[v]|$, taking
the first in list order in a tie. Use $f(\varnothing)=0$ and
\[
  f(A)=1+\max_{u\in A\cap N[v]} f(A\setminus N[u]).
\]
Indeed, every maximum independent set of $A$ meets $N[v]$, since
otherwise we could add $v$. Each branch gives an independent set on
including $u$. This proves the recurrence by induction. Starting with
the whole list and storing each visited subset once gives the following
counts, including the empty subset. A half-turn preserves the graph.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Block & $X$ & $Y$ & $G$ & $C$ & $B$ & $L$\\
\midrule
Interiors & 30 & 30 & 37 & 37 & 31 & 31\\
Edges among interiors & 71 & 69 & 81 & 80 & 65 & 65\\
Ports & 4 & 4 & 3 & 3 & 2 & 2\\
Subsets visited & 733 & 508 & 653 & 928 & 230 & 223\\
Augmented maximum & 10 & 10 & 12 & 12 & 10 & 10\\
\bottomrule
\end{tabular}
\end{center}

\begin{table}[h]
\centering
\caption{Selected interiors in local order, starting at zero.
The turns of $G$ and $C$ use their own lists.}\label{marks}
\smallskip
\begin{tabular}{@{}ll@{}}
\toprule
Block & Indices\\
\midrule
$X,X'$ & $0,2,8,11,12,15,19,22,25,27$\\
$Y,Y'$ & $0,3,5,8,10,18,21,22,25,27$\\
$G$    & $1,4,8,12,15,18,21,26,27,28,29,30$\\
$C$    & $2,4,7,9,12,15,18,21,26,27,28,29$\\
$G'$   & $1,3,4,12,14,15,21,23,27,28,29,30$\\
$C'$   & $1,3,6,11,14,17,23,25,27,28,29,30$\\
$B,B'$ & $0,2,9,11,17,19,21,22,23,24$\\
$L,L'$ & $0,2,9,11,14,16,18,21,22,23$\\
\bottomrule
\end{tabular}
\end{table}

\section{Finite patches and the limit}

Take any finite set $F$ of cell origins. Keep all their interiors and
just those shared sites incident to two retained blocks. By
Lemma~\ref{assign} and the local calculations, every independent set
has size at most
\[
   2(10+10+12+12+10+10)|F|=128|F|.
\]
The marks attain this number, since no marked site is shared.
In particular, selections which vary from cell to cell satisfy the same
bound. No extension of a selection past the boundary is required.

\begin{proof}[Proof of Theorem~\ref{main}]
Take $F=\{mU+nV:0\le m,n<M,\ m,n\in\mathbb Z\}$. Fourteen joins
have zero shift. Labels 397 and 406 cross one horizontal index step,
400 and 401 one vertical index step. Each of these four contributes
$M(M-1)$ sites, so
\[
 |P_M|=(392+14)M^2+4M(M-1)=410M^2-4M.
\]
\newpage
\noindent Since $\al(P_M)=128M^2$, the finite gain is
\[
  69|P_M|-221\al(P_M)=2M(M-138).
\]
Thus $M=139$ gives $7\,921\,054$ sites, a maximum of $2\,473\,088$
and a positive margin of 278. It is the first strict square in this family.

Set $g(0)=0$. Minimising packings exist since only finitely many integer
values of $\al$ are possible at each size. Placing two minimisers far
apart gives $g(m+n)\le g(m)+g(n)$. For fixed $t\ge1$ write $n=qt+r$,
$0\le r<t$. Then $g(n)\le qg(t)+r$, so the limit superior of $g(n)/n$
is at most $g(t)/t$. Taking the infimum over $t$ gives the limit, since
that infimum also bounds every ratio from below. Hence
\[
   \lim_{n\to\infty}\frac{g(n)}n
   \le \lim_{M\to\infty}\frac{128M^2}{410M^2-4M}
   =\frac{64}{205}.
\]
The stated difference follows from $69\cdot205-64\cdot221=1$.
\end{proof}

\section{Reproducing the checks}

Run \texttt{python3 -I -B anc/verify.py} from the source directory with
Python 3.9 or later and its standard library. The constructor rebuilds
the integer table in \texttt{anc/cell.json}. The separate verifier reads
that table directly, bounds shifts by inverting the period matrix with
outward intervals and skips pairs certified too far apart. Expect
966 contacts, 128 marks and \texttt{PASS 64/205 < 69/221}. The printed
construction suffices without the original search. Sharpness on these
patches gives no matching lower bound for $g(n)$.

A separate Lean~4.8.0 proof with Mathlib checks the encoded integer
instance. It proves separation over all translates, the exact square
counts (\texttt{Coin.Data.exact\_square}) and the upper bound for
the Euclidean guarantee (\texttt{Coin.public\_form}). The transcription
from the printed recipe to those integers and the reported contact and
recursion counts are checked separately, outside Lean.

\section*{Contributions and use of AI}
Adrián Castro Puertas chose the question and directed a geometry-first
test against the 442-site construction. OpenAI Codex (GPT-6) developed
the placement, proofs, programs, Lean formalisation, figure and text.
The text is AI-generated. A ChatGPT Pro review of an earlier draft
identified the isomorphism on page~3 and the 130-site selection on
page~4. No independent human review is claimed.

\end{document}